\documentclass[11pt,a4paper]{amsart}
\usepackage[margin=1.12in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\allowdisplaybreaks[1]
\newcommand{\C}{\mathbb C}
\newcommand{\PP}{\mathbb P}
\newcommand{\cA}{\mathcal A}
\newcommand{\cD}{\mathcal D}
\newcommand{\cP}{\mathcal P}

\newcommand{\ii}{\mathrm i}
\newcommand{\one}{\mathbf 1}
\newcommand{\br}{\mathrm{br}}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\gr}{gr}

\title[Commutator ranks of divisor monodromy]{Three base points and commutator ranks\\ of divisor monodromy}
\hypersetup{pdftitle={Three base points and commutator ranks of divisor monodromy},pdfauthor={Rui Hao}}
\author{Rui Hao}
\dedicatory{\upshape This is the thirteenth paper in the series \emph{Complex Geometry of Integers}.}
\date{}

\begin{document}
\begin{abstract}
We compare local monodromy at distinct squarefree integers with the same
number $r\ge7$ of prime factors in a triangular differential system
indexed by divisibility. A test returns the rank of a linear combination
of monodromy differences and their pairwise commutators. The two
centres share the relative base points and the coefficients, which
may depend on the points. Two generic base points never suffice.
For odd centres, three generic points suffice exactly when
$\binom rj=\binom{r+1}{j-1}$ for some $3\le j\le (r-1)/2$.
At the first such size, $r=14$, each centre has $1001$ exceptional
directions on a common projective line, disjoint from those of any
other centre in a fixed finite list. In the three-point case with
this binomial equality, identifying one of $n$ listed odd centres
takes exactly $n-1$ exact rank queries in the worst case. Centres
of opposite parity are always separated by three generic points.
The proof reduces the odd case to weighted inclusion matrices on
a Boolean lattice.
\end{abstract}
\maketitle

\section{The comparison problem}

Moving the base point of a local monodromy matrix preserves its conjugacy
class. Ranks of combinations of matrices based at several points can
depend on the relative positions of the conjugating matrices. We study
this dependence for a system in which the nonzero entries of the residue
at an integer record strict divisibility among its proper divisors.

For an integer $m\ge2$, let $V_m$ have basis $u_e$, $2\le e\le m$,
with dual basis $u_e^*$. Put
\[
 w_e=\sum_{\substack{f\mid e\\1<f<e}}u_f,\qquad
 X_e=w_e u_e^*,\qquad
 K_e(z)=\frac{\pi}{e}\cot\frac{\pi z}{e}
       -\frac1z-\frac1{z-e}-\frac1{z+e}.
\]
On the plane with the integers removed consider the system
\begin{equation}\label{eq:connection}
 2\pi\ii\,\frac{dZ}{dz}=L_m(z)Z,\qquad
 L_m(z)=\sum_{e=2}^m K_e(z)X_e .
\end{equation}
The poles of $K_e$ are the integers $ke$, $|k|\ge2$, each with residue
one. For $0<|my|<1$ let $I+N_m(y)$ be the transport around
\[
 z(\theta)=m+my\exp(\ii\theta),\qquad 0\le\theta\le2\pi .
\]
All matrices at a given centre are expressed in the constant basis above.
In particular a simultaneous change of basis at that centre has no effect
on the ranks below.

Let $m$ and $m'$ be distinct odd squarefree integers, each a product
of $r\ge7$ primes.
Use the same relative parameters $y_0,\ldots,y_{k-1}$ at both centres,
with $0<|y_i|<1/\max(m,m')$. At $m$ write $N_i=N_m(y_i)$. We allow the
single matrix
\begin{equation}\label{eq:test}
 \mathcal T_m(a,b)=
 \sum_{i=0}^{k-1}a_iN_i+\sum_{0\le i<j<k} b_{ij}[N_i,N_j],
 \qquad [A,B]=AB-BA ,
\end{equation}
where $a\in\C^k$ and $b$ is a skew-symmetric $k\times k$ matrix.
The same coefficients are used in $\mathcal T_{m'}(a,b)$.
They may be chosen after the base points are given. We ask for the
least $k=k_{\br}$ at which the two ranks can differ for generic tuples of
base points, setting $k_{\br}=\infty$ if there is no such $k$.
Generic means outside a proper complex analytic subset of the common
parameter domain. The results also hold generically on any open interval
of admissible positive real parameters.

\begin{theorem}\label{th:main}
Under the preceding hypotheses $k_{\br}\ge3$, and
\begin{equation}\label{eq:criterion}
 k_{\br}=3\quad\Longleftrightarrow\quad
 \binom rj=\binom{r+1}{j-1}
 \quad\text{for some }\quad 3\le j\le\lfloor(r-1)/2\rfloor .
\end{equation}
If the equality fails, the theorem leaves open the effect of four or
more points. The first four values of $r$ for which equality holds are $14,103,713,4894$.
\end{theorem}

We give the rank formula behind the criterion. For $k=3$ let
$W=\{v\in\C^3:\sum v_i=0\}$. A nonzero $b$ has image a plane.
If $\im b\ne W$, the intersection $\im b\cap W$ is a line, giving a
direction $[v]\in\PP(W)$. Define
\[
 h_j=\binom rj,\quad q=\lfloor(r-1)/2\rfloor,\quad
 t_j=h_j-h_{j-1},\quad f_j=h_{j-2},
\]
\[
 R=\sum_{a=3}^{r-1}\min(h_{a-2},h_a)+
       \sum_{j=3}^{q}\min(t_j,f_j).
\]

\begin{theorem}\label{th:ranks}
For generic triples, simultaneously for all $b\ne0$ with $\im b\ne W$,
the rank of $\mathcal T_m(0,b)$ is $R$ except at a finite set of
directions $[v]$, where it is $R-1$.
If \eqref{eq:criterion} has no admissible $j$, this set is empty.
Otherwise $j$ is unique and the set has $\binom r{j-2}$ elements.
The corresponding sets for $m$ and $m'$ are disjoint.
All remaining tests \eqref{eq:test} at three points give equal ranks
at the two centres.
\end{theorem}

For $r=14$ the ranks in Theorem~\ref{th:ranks} are $11417$ and $11416$.
The $1001$ exceptional directions count points of $\PP(W)$. Several
different coefficient planes can have the same intersection with $W$.

The order of choices matters. At any fixed coefficient plane the two
generic ranks agree by Lemma~\ref{lem:fixed}. Theorem~\ref{th:ranks}
fixes the triple first and controls all coefficient planes at once.
Section~\ref{sec:list} applies this distinction to identification
from a finite list, including a real-coefficient result at $r=14$.
Proposition~\ref{prop:parity} treats the comparison of an even and
an odd centre.

\subsection*{Context and method}
Singmaster \cite{Singmaster} studied the repeated binomial coefficients
in \eqref{eq:criterion} and gave a Fibonacci parametrization. Their role
here comes from a square block in the quotient of two images of
monodromy operators. The full rank of the unweighted inclusion matrices
is classical \cite{Gottlieb}. The weighted blocks have the form
$A\diag(z)B$, a sum of rank-one matrices with independent parameters.
The generic rank question for such sums is related to linear matroid
intersection \cite{GT}. We need the rank at \emph{every} direction
on a general projective line, with the same parameters at labels common
to the two centres. We first identify the line arising from the analytic
system. We then prove the required rank and irreducibility statements
by the symmetric group action on the middle layer.

\section{Local transport and common inputs}\label{sec:input}

Fix $m$. Let $\cD=\{f:1<f<m,\ f\mid m\}$ and put
\[
 U=\operatorname{span}\{u_f:f\in\cD\},\qquad
 T=\sum_{f\in\cD}X_f,\qquad J=\im T .
\]
Here $T$ is the residue of $L_m$ at $m$. On $U$ it is the strict
divisibility matrix, and on the remaining basis vectors it is zero.
Write $\cA$ for the span of all positive length products of the $X_e$.
It is a nilpotent associative algebra since
\[
 X_aX_b=\one_{\{a\mid b,\ a<b\}}w_a u_b^* .
\]
Both $U$ and $J$ are invariant under this algebra. Indeed $J$ is spanned
by the $w_f$ with $f\in\cD$, and $X_e w_f$ is either zero or $w_e$
with $e$ a strict divisor of $f$.

\begin{lemma}\label{lem:normal}
The matrix $N_m(y)$ extends holomorphically to $|my|<1$ and satisfies
\begin{align}
 N_m(y)&=g(y)(\exp T-I)g(y)^{-1},\qquad
       g(0)=I,\quad g(y)\in I+\cA, \label{eq:gauge}\\
 2\pi\ii\,N_m'(y)&=[mL_m(m+my),N_m(y)].\label{eq:derivative}
\end{align}
In particular $\im N_m(y)=J$.
\end{lemma}
\begin{proof}
Write the equation in $y$ as $Z'=(B/y+D(y))Z$ with
$B=T/(2\pi\ii)$ and $D$ holomorphic. In a fundamental solution
$g(y)y^B$, the coefficient $g_n$ for $n\ge1$ is determined by
\[
 (nI-\operatorname{ad}_B)g_n
   =\sum_{a=0}^{n-1}D_a g_{n-1-a},\qquad g_0=I ,
\]
where $\operatorname{ad}_B X=BX-XB$. The inverse on the left is a
finite sum of powers of $\operatorname{ad}_B$ and has norm at most $C/n$.
The coefficients lie in $\cA$ for $n>0$. A scalar majorant is given by
the solution of $b'=C(\sum_a\|D_a\|y^a)b$, $b(0)=1$, using a
submultiplicative norm with $\|I\|=1$. Thus $g$ converges on the disc
and is invertible there by nilpotence. Continuation around $0$ gives
\eqref{eq:gauge}, and differentiation gives \eqref{eq:derivative}.
Since $\exp T-I$ is $T$ times an invertible polynomial in $T$ and
$g(y)J=J$, the image is $J$.
\end{proof}

\subsection{Two inputs for every centre and three for odd centres}
In this subsection and the next we also allow even squarefree
centres with $r\ge7$. For any prime $p\mid m$ choose distinct
primes $q,s$ dividing $m$ other than $p$. The functional
\[
 \ell_p=\tfrac12\big(u_{m/(pq)}^*+u_{m/(ps)}^*-u_{m/(qs)}^*\big)
\]
satisfies $\ell_p(w_d)=\one_{\{d=m/p\}}$ for $d\in\cD$.
Indeed, $m/(pq)$ is a strict divisor of just $m/p$ and $m/q$
among the proper divisors of $m$, and likewise for the other two terms.

\begin{lemma}\label{lem:stack}
For generic parameters, the map
\[
 V_m\longrightarrow J^k,\qquad v\longmapsto (N_i v)_{i=0}^{k-1}
\]
is onto for $k=1,2$. For $k=3$ it is onto generically if $m$ is odd
and never onto if $m$ is even.
\end{lemma}
\begin{proof}
Every term of \eqref{eq:gauge} contributing to column $e$ follows a
strict divisor chain containing at least one factor $X_d$, $d\in\cD$,
from $\exp T-I$. Its output is a multiple of some $w_b$ with
$b\in\cD$ and $b\mid e$. For even $m$ this shows that $\ell_2N_m(y)$
is supported on just the two possible columns $m/2,m$. Applying
$\ell_2$ to all three outputs gives rank at most two, proving the
failure of surjectivity.

For the positive assertions, the case $k=1$ follows from
Lemma~\ref{lem:normal}. For $k=2$, or $k=3$ and $m$ odd, process the
composite $f\in\cD$ in increasing order. Put $d=m/f$.
We first treat the following ordinary columns.
\begin{itemize}
\item If $k=2$ and $d>2$, use $f,af$ for a prime $a\mid d-1$.
\item If $k=3$ and $d\ge5$, use $f,2f,af$ for a prime $a\mid d-2$.
Here $d$ is odd, so $a$ is odd and coprime to $d$.
\end{itemize}
In both cases the chosen indices are less than $m$ and their
greatest common divisor with $m$ is $f$. Thus the lists for distinct
$f$ are disjoint. Modulo $J_{<f}=\operatorname{span}
\{w_b:1<b<f,\ b\mid f\}$ the indicated columns satisfy
\[
 N_m(y)u_{af}\equiv F_a(y)w_f,\qquad F_1=1,
\]
where $a$ now denotes any of the chosen multipliers.
This follows from the chain description. For column $f$ the only
contribution modulo $J_{<f}$ is the linear term $X_f$.
A maximal proper divisor of $f$ witnesses $w_f\notin J_{<f}$.

For each prime multiplier $a$, equation \eqref{eq:derivative} gives
\[
 2\pi\ii\,F_a'(y)=-mK_{af}(m+my).
\]
Indeed left multiplication sends $w_f$ into $J_{<f}$.
For right multiplication only $f$ among the proper divisors of $af$
is a multiple of $f$, so $N_m(y)w_{af}\equiv w_f$.
The kernel is nonzero. With two prime multipliers $2,a$ the kernels
have respective poles at $4f,a^2f$ absent from the other kernel.
Consequently the $k$ coefficient germs are linearly independent.
Their evaluation vectors span $\C^k$, so the evaluation matrix at
$k$ generic points is invertible. This holds simultaneously for
all the finitely many $f$. By subtracting components already obtained
from smaller divisors we obtain all $k$ copies of $w_f$.

The only possible remaining divisor is $f=m/p$, where $p=2$ for
$k=2$ or $p=3$ for $k=3$. In either case $f$ is the largest proper
divisor. Write $H=\ker(\ell_p|_J)$, spanned by the $w_b$ for
$b\in\cD$ other than $f$. The preceding columns already give $H^k$.
Use $f,m$ for $p=2$ and $f,2f,m$ for $p=3$. In $J/H$ the same
calculation gives $F_1=1$ and the displayed derivative for each
prime multiplier, including $a=p$. In fact $\cA J\subset H$,
and $f$ is the sole proper divisor of $m$ divisible by $f$.
The kernel argument therefore gives all $k$ copies of $J/H$.
\end{proof}

\subsection{Reduction to coefficient planes}
For the next rank reduction assume $k\le2$ or that $m$ is odd and
$k=3$. We work at parameters satisfying Lemma~\ref{lem:stack}.
For $c\in\C^k$ write $R_c=\sum_i c_i N_i|_J$.
By Lemma~\ref{lem:stack}, the image of \eqref{eq:test} is the sum of
the images on $J$ of
\begin{equation}\label{eq:columns}
 a_j I_J+\sum_i b_{ij}N_i|_J,\qquad 0\le j<k .
\end{equation}
If $a\ne0$ one of these operators is invertible by nilpotence, so
the rank is $\dim J$, a function of $r$ alone. If $a=0$ and $b\ne0$
with $k\le3$, the image is $R_uJ+R_vJ$ for any basis $u,v$ of
$\im b$. Conversely every plane is realized by $uv^{\mathsf T}-vu^{\mathsf T}$.

\begin{lemma}\label{lem:fixed}
For any fixed plane of coefficients the generic dimension of
$R_uJ+R_vJ$ depends only on $r$ and the plane.
\end{lemma}
\begin{proof}
Restrict the system to $U$, where only the terms indexed by $\cD$
survive. Let $\cA_U$ be the algebra generated there by the $X_f$,
without adjoining the identity. We show that the Zariski closure of
the monodromy group of the restricted system is $I+\cA_U$.
Transport lies in this group by the finite iterated integral expansion.
Modulo $\cA_U^2$, the transport around a based positive loop at $2f$
is
\[
 I+X_f+\sum_{\substack{d\in\cD,\ d<f\\d\mid 2f}}X_d .
\]
Indeed $K_d$ has a pole at $2f$ only if $d\mid 2f$ and $d\le f$.
All residues are one and the connecting paths cancel to first order.
This argument also applies to even centres. For any unipotent matrix $M$
in the group the closure contains $\exp(t\log M)$ for all complex $t$,
by polynomial dependence and the integer powers. Elimination in
increasing order of $f$ therefore realizes $I+tX_f$ modulo $\cA_U^2$
in the closure.

A nonzero product $X_{f_1}\cdots X_{f_l}$ requires a strict chain
$f_1\mid\cdots\mid f_l$. Taking successive group commutators realizes
$I+tX_{f_1}\cdots X_{f_l}$ modulo $\cA_U^{l+1}$. In fact a commutator
of elements of orders $a,b$ in the power filtration has leading term
the matrix bracket modulo $\cA_U^{a+b+1}$, and the reversed product
vanishes along a strict chain. These products span every successive
quotient. Matching an arbitrary group element one quotient at a time
proves the assertion.

By \eqref{eq:gauge}, $N_m(y)|_U$ lies in the conjugacy orbit of
$(\exp T-I)|_U$ under $I+\cA_U$. Any polynomial vanishing on the local
family also vanishes on this orbit. Indeed \eqref{eq:derivative}
continues the family along closed paths by conjugation by monodromy,
whose closure was just computed. For independently varying base points
the same argument may be applied in each variable. Thus the generic rank
for a fixed plane equals its maximum over the product of these orbits.
Relabelling the primes identifies the restricted algebras, the residue
matrices and the subspaces $J$ at the two centres. This proves the lemma.
\end{proof}

At two points the only nonzero skew coefficient plane is $\C^2$.
At three points for odd centres the plane $W$ itself is also fixed. Lemma~\ref{lem:fixed}
settles both cases, since the two generic conditions hold simultaneously
on the common parameter domain. For the varying planes we must keep track
of the labels shared by the two centres.

\begin{proposition}\label{prop:parity}
For any two distinct squarefree centres with the same $r\ge7$,
one or two generic base points never suffice. If the centres have
opposite parity, $k_{\br}=3$ and a linear combination of the $N_i$
alone suffices at three generic points.
\end{proposition}
\begin{proof}
The fixed-plane argument for $k=2$ applies to either parity.
For the even centre choose $a\ne0$ with
$\sum_{i=0}^2 a_i\ell_2N_i=0$. Such an $a$ exists since these
three rows are supported on at most two columns.
With $b=0$ the image lies in $\ker(\ell_2|_J)$, of dimension
$\dim J-1$. At the odd centre the same coefficients give the full
image $J$ by Lemma~\ref{lem:stack}. Its dimension depends only on $r$.
\end{proof}

For the rest of the paper both centres are odd. We leave the
three-point comparison of two even centres open.

\section{The quotient by a first image}\label{sec:quotient}

Let $\cP$ be the prime set of $m$. Label an active basis vector $u_f$
by the subset $S\subset\cP$ with product $p_S=\prod_{p\in S}p=m/f$.
Write $\Gamma_a$ for the $a$-subsets and $U_a=\C^{\Gamma_a}$, so that
$U=\bigoplus_{a=1}^{r-1}U_a$. An operator has degree at least $b$
if it sends each $U_a$ into the sum of the layers of indices at least
$a+b$. Let $C_a:U_{a-1}\longrightarrow U_a$ send a subset to the sum
of its one-element extensions, and let $C$ be the sum of these maps
on the indicated layers. Then
\begin{equation}\label{eq:boolean}
 T|_U=\exp C-I,\qquad
 J=\im C=\bigoplus_{a=2}^{r-1}\im C_a .
\end{equation}
Indeed, adjoining $b$ specified elements in all orders gives $b!$
paths. The restriction of every $N_i$ to $U$ has degree at least one
and degree-one component $C$, by \eqref{eq:gauge}.

A product of consecutive covers from layer $a$ to layer $b$ has rank
$\min(h_a,h_b)$. Here is a proof of the inclusion matrix result we use.
On the full Boolean lattice let $C$ also include the outer covers and
put $D=C^{\mathsf T}$. Direct counting gives
$(DC-CD)|_{U_a}=(r-2a)I$. For $x\in U_i$ with $Dx=0$ one has
\[
 DC^\ell x=\ell(r-2i-\ell+1)C^{\ell-1}x .
\]
With the standard Hermitian norm this shows that a nonzero $x$ of
this kind starts a chain running precisely from $i$ to $r-i$.
In particular $i\le r/2$. Each chain is invariant under $C,D$, and
so is its orthogonal complement. Choosing a homogeneous vector in
the lowest occupied degree of each successive complement gives an
orthogonal decomposition into such chains. The chains meeting both
$a$ and $b$ are exactly those meeting the layer farther from the
middle, proving the rank formula. Omitting the two outer layers does
not alter any product between interior layers.

Take a plane other than $W$ with basis $u,v$ such that $\sum_i u_i=1$
and $\sum_i v_i=0$. We compute
\begin{equation}\label{eq:rank-sum}
 \dim(R_uJ+R_vJ)=\rank R_u+\rank(J\xrightarrow{R_v}J/R_uJ).
\end{equation}
Use the decreasing filtration by sums of layers of index at least $a$,
with its induced filtrations on subspaces and quotients.

\begin{lemma}\label{lem:gap}
For every such $u$,
\[
 \gr_a(R_uJ)=\im(C_aC_{a-1})\quad (3\le a\le r-1),\qquad
 \rank R_u=\sum_{a=3}^{r-1}\min(h_{a-2},h_a).
\]
Among indices $a=j+1\ge4$ the only nonzero layers of $J/R_uJ$ occur at
$3\le j\le q$. At these layers the quotient identifies through
$C_{j+1}$ with $U_j/\im C_j$.
\end{lemma}
\begin{proof}
Parametrize $J$ by $C:U\to J$. The degree-two part of $R_u C$
is $C^2$, all further terms having greater degree. In the layers where
$C_a C_{a-1}$ is injective, all earlier two-step maps are also injective
by symmetry and unimodality of $h_a$. An input starting earlier than
$a-2$ cannot have its first nonzero output at $a$. In the remaining
layers $C_a C_{a-1}$ is surjective, and the full target already occurs
in the associated graded image. This proves the first statements.
Subtracting dimensions gives
\[
 \dim\gr_a(J/R_uJ)=\min(h_{a-1},h_a)-\min(h_{a-2},h_a).
\]
For $a=j+1\ge4$ this is positive exactly in the indicated range.
There $C_{j+1}$ is injective, giving the asserted identification.
\end{proof}

\subsection{Two successive inclusions}
For an integer label $b\ge2$ define the germ at zero
\[
 G_b(y)=\log\left(\frac{\sin(\pi b y)}{\pi b y}\right)
       -\sum_{\epsilon=0,\pm1}
          \log\left(1+\frac{y}{1+\epsilon/b}\right),
 \qquad G_b(0)=0 .
\]
For $f\in\cD$ one has
$G_{m/f}'(y)=mK_f(m+my)-1/y$.
Let $D_a(y)$ be diagonal on $U_a$ with entries $G_{p_S}(y)$,
and put $D_a[v]=\sum_i v_iD_a(y_i)$.

The degree-two component of $2\pi\ii\sum_i v_iN_i|_U$ from $U_{j-1}$
to $U_{j+1}$ equals
\begin{equation}\label{eq:two}
 C_{j+1}\big(D_j[v]C_j-C_jD_{j-1}[v]\big).
\end{equation}
In fact the degree-one component of $mL_m(m+my)$ from $U_a$ to
$U_{a+1}$ is $C_{a+1}(y^{-1}I+D_a'(y))$. The degree-two part of
\eqref{eq:derivative} uses only these components and the degree-one
part of $N_m$. The singular terms cancel. Integration gives
\eqref{eq:two} because $\sum v_i=0$ removes the integration constant.

The map $R_v$ on $J$ raises the layer index by at least two.
The quotient layers at $2,3$ are therefore unreachable.
For $3\le j\le q$ the source layer $J\cap U_{j-1}$ is parametrized
injectively by $C_{j-1}:U_{j-2}\to U_{j-1}$. Put
\[
 P_j=C_jC_{j-1},\qquad \pi_j:U_j\longrightarrow U_j/\im C_j .
\]
Using Lemma~\ref{lem:gap} in \eqref{eq:two}, the second term disappears
in the quotient. Thus, after multiplication by $2\pi\ii$, the quotient
map in \eqref{eq:rank-sum} is block lower triangular with diagonal blocks
\begin{equation}\label{eq:block}
 B_j(v)=\pi_j D_j[v]P_j,\qquad
       \text{of size }t_j\times f_j,\qquad 3\le j\le q .
\end{equation}
Here we choose any bases compatible with the filtrations. Source layers
beyond $q-1$ map to zero in the quotient. The blocks below the diagonal
can depend on $u$.

\begin{lemma}\label{lem:triangular}
If all nonsquare diagonal blocks in \eqref{eq:block} have full rank at
$v$, then
\[
 \dim(R_uJ+R_vJ)=\sum_{a=3}^{r-1}\min(h_{a-2},h_a)
                          +\sum_{j=3}^{q}\rank B_j(v).
\]
\end{lemma}
\begin{proof}
The ratio
\[
 \frac{t_j}{f_j}=
 \left(\frac{r-j+1}{j}-1\right)\frac{r-j+2}{j-1}
\]
strictly decreases over the indicated range. Hence there is at most
one square block. Starting at the top, each tall full-column-rank block
allows row operations eliminating all entries below it, since its rows
span the entire column coordinate space of that block. These operations
leave later columns unchanged. Starting at the bottom, each wide
full-row-rank block allows column operations eliminating all entries
to its left without affecting earlier rows. If there is a square block
it is now isolated, even when singular. Apply \eqref{eq:rank-sum} and
Lemma~\ref{lem:gap}.
\end{proof}

\section{A general line of diagonal weights}\label{sec:line}

We first allow independent indeterminates $z_S$ at the sites
$S\in\Gamma_j$. The next lemma isolates the group property needed for
the entire line to have maximum rank. A permutation action is primitive
if it is transitive and the only invariant partitions are the singleton
partition and the one-part partition.

\begin{lemma}\label{lem:transitive}
Let $X$ have $N$ elements, let $A:\C^X\to\C^t$ be onto and
$B:\C^f\to\C^X$ injective, with $t,f>0$. Suppose a transitive
permutation group on $X$ preserves $\ker A$ and $\im B$.
For $M(z)=A\diag(z_x)B$ the following hold.
\begin{enumerate}
\item If $t\ne f$, the locus where $\rank M(z)<\min(t,f)$ has
codimension at least two.
\item If $t=f$, the determinant is nonzero. If also $t<N$ and the
action is primitive, the determinant is irreducible and involves
every variable.
\end{enumerate}
\end{lemma}
\begin{proof}
For $S\subset X$ let $a(S)$ be the rank of the columns of $A$ in $S$
and $b(S)$ the rank of the rows of $B$ in $S$. The group preserves
both rank functions. Translate a column basis of $A$ by a uniform group
element. Its expected intersection size with $S$ is $t|S|/N$, and each
intersection is independent. The same argument for $B$ gives
\begin{equation}\label{eq:average}
 a(S)\ge t|S|/N,\qquad b(S)\ge f|S|/N .
\end{equation}

Suppose $t\ge f$. For a projective vector $[x]\in\PP^{f-1}$
stratify by the exact support $S$ of $Bx$, which is nonempty. Its
stratum has dimension at most $f-b(X\setminus S)-1$. At fixed $[x]$
in this stratum the equation $M(z)x=0$ gives $a(S)$ independent linear
conditions on $z$. Projection of the resulting incidence variety to
the parameter space therefore has closure of codimension at least
\[
 a(S)-f+b(X\setminus S)+1\ \ge\ 1+(t-f)|S|/N .
\]
There are finitely many supports. For $t>f$ the right side is strictly
greater than one. For $t=f$ the rank-deficient locus is proper.
Transposing gives the other rectangular case, since a permutation
preserving a subspace preserves its annihilator in the dual permutation
representation.

In the square case $F=\det M$ is homogeneous of degree $t$ and has
degree at most one in each variable, since each variable multiplies
a matrix of rank at most one. Permuting the variables by a group element
multiplies $F$ by a nonzero scalar, by the induced changes of basis in
the quotient by $\ker A$ and in $\im B$. Thus every variable occurs.
Distinct irreducible factors have disjoint variable sets, and no
factor is repeated. Unique factorization makes these sets an invariant
partition. The singleton partition would give degree at least $N$.
Primitivity and $t<N$ leave a single factor.
\end{proof}

Apply the lemma with $X=\Gamma_j$, $A=\pi_j$, $B=P_j$ in any bases.
Both relevant subspaces are invariant under permutations of $\cP$.
The action on $\Gamma_j$ is primitive since $r>2j$.
Indeed, suppose an invariant partition puts two distinct sets $S,T$
in one part. Transpose an element of $T\setminus S$ with an element
outside $S\cup T$. This fixes $S$, so $T$ and a set differing from
$T$ by one exchange are in the same part. All such adjacent pairs are
equivalent under the group, and successive exchanges connect any two
$j$-sets. Thus the partition has only one part. The rank hypotheses
follow from the inclusion matrix calculation, and $t_j<h_j$.

\subsection{Shared integer labels}
Let $\mathcal L$ be the union of the integer labels $p_S$ from
both centres for $3\le |S|\le q$. Use one coordinate $z_b$ on
$\C^{\mathcal L}$ for each distinct integer $b$. In particular the
same product of primes at the two centres has just one coordinate.
For a fixed layer within a centre all its coordinates are distinct by
unique factorization. Lemma~\ref{lem:transitive} continues to apply
after adjoining the unused variables.

If a square block exists, the label sets of that layer at the two
centres are different. A prime belonging to only one centre belongs
to some $j$-subset there. Every label occurs in its determinant,
so the two irreducible homogeneous polynomials are nonproportional.
Their common zero set has codimension at least two.

\begin{lemma}\label{lem:line}
For a general pair $\xi,\eta\in\C^{\mathcal L}$ put
$z=\lambda\xi+\mu\eta$. At every $[\lambda:\mu]\in\PP^1$ all
rectangular blocks at both centres have full rank. Each square block
has exactly $t_j$ distinct singular directions, each of corank one.
The two sets of singular directions are disjoint.
\end{lemma}
\begin{proof}
A general line in the projective parameter space avoids any fixed
closed set of codimension at least two. Indeed, in dimension $n$ the
incidence of points of that set and lines through them has dimension
at most $(n-2)+(n-1)<2n-2$, the dimension of the space of lines.
Apply this to the rectangular rank loci and the common zero set above.
For each irreducible determinant hypersurface its singular locus
also has codimension at least two in the ambient space, by
characteristic zero. At a smooth point the lines tangent there are
a hyperplane condition among lines through the point. Their union in
the space of lines is contained in a proper closed subset by the
same dimension count. Hence a general line cuts each hypersurface
in simple roots, whose number is the degree $t_j$. A matrix of
corank at least two has zero adjugate and cannot give a simple
determinant root.
\end{proof}

\subsection{The line supplied by the base points}
For $v=(-\lambda-\mu,\lambda,\mu)$ the coordinate of $D_j[v]$
at the integer $b$ is $\lambda\xi_b+\mu\eta_b$, where
\begin{equation}\label{eq:parameters}
 \xi_b=G_b(y_1)-G_b(y_0),\qquad
 \eta_b=G_b(y_2)-G_b(y_0).
\end{equation}

\begin{lemma}\label{lem:density}
The pairs in \eqref{eq:parameters} are Zariski dense in
$\C^{\mathcal L}\times\C^{\mathcal L}$, even with $y_0$ fixed.
\end{lemma}
\begin{proof}
Along a small positive loop about $1/a$, for $a\in\mathcal L$, the
increment of $G_b$ divided by $2\pi\ii$ is $\one_{\{a\mid b\}}$.
The sine has a simple zero exactly in this case, and none of the
subtracted logarithms has a singularity at a positive point.
The loops can be reached by paths avoiding the discrete set of
singularities of all these finitely many germs. In increasing order
of the integer labels the increment matrix is upper triangular with
unit diagonal.

A polynomial identity for \eqref{eq:parameters} continues along
these paths independently in $y_1$ and $y_2$. At the initial parameters
it therefore holds on a translate of
$(2\pi\ii\mathbb Z)^{2|\mathcal L|}$. This set is Zariski dense by
applying the
one-variable polynomial zero bound in each coordinate.
\end{proof}

The analytic family thus meets every required Zariski open condition
in Lemma~\ref{lem:line}. The inverse image of their exceptional set is
a proper analytic subset. This argument uses analytic continuation of
the individual logarithms only to exclude polynomial identities.
The resulting base points can all be taken in the original common disc.
Vanishing throughout a product of real open intervals would imply
holomorphic vanishing by the one-variable identity theorem in turn.
This also proves the real-parameter assertion in Section~1.

\begin{proof}[Proof of Theorems~\ref{th:main} and~\ref{th:ranks}, apart
from the enumeration]
The rank reduction \eqref{eq:columns} settles all tests with $a\ne0$.
The remaining one-point tests vanish. The fixed planes at two and
three points give equal ranks by Lemma~\ref{lem:fixed}. At three
points every other plane admits the basis $u,v$ used in
\eqref{eq:rank-sum}. Lemmas~\ref{lem:triangular}, \ref{lem:line}
and~\ref{lem:density} give the stated rank formula for all these
planes simultaneously.

Equality $t_j=f_j$ is equivalent by Pascal's identity to
$h_j=h_{j-1}+h_{j-2}=\binom{r+1}{j-1}$. In this case choose an
exceptional direction $[v]$ at $m$ and any $u$ of coordinate sum one.
The common matrix $b=uv^{\mathsf T}-vu^{\mathsf T}$ gives ranks
$R-1$ at $m$ and $R$ at $m'$. In the absence of a square block all
these planes give rank $R$ on both sides. This proves the criterion.
\end{proof}

\section{Identifying a centre from a finite list}\label{sec:list}
Fix a known list of $n\ge2$ distinct odd squarefree centres with
the same $r\ge7$. Fix one common generic triple of relative parameters
with $0<|y_i|<1/\max_m m$, the maximum taken over the list.
An unknown centre belongs to the list. Each query specifies the
coefficients in \eqref{eq:test} and returns only the exact rank.
Coefficients may depend on the list, the triple and previous answers.
We count queries, without charging for finding roots or representing
exact coefficients.

\begin{corollary}\label{cor:list}
If \eqref{eq:criterion} holds, the minimum worst-case number of
queries for certain identification is $n-1$. A nonadaptive list
attains this minimum. Otherwise no number of queries suffices
at this triple.
\end{corollary}
\begin{proof}
Intersect the generic conditions of Theorem~\ref{th:ranks} for
all pairs. This is a finite intersection on a common parameter
domain, and the exceptional direction sets are pairwise disjoint.
Thus for each query all candidates return the same rank with at
most one exception. Following the common answer whenever more than
one candidate remains eliminates at most one per query. This proves
the lower bound even for adaptive choices. If a square block exists,
select an exceptional direction for each of the first $n-1$ candidates.
For each direction $[v]$ take $a=0$ and
$b=uv^{\mathsf T}-vu^{\mathsf T}$ with $u$ of coordinate sum one.
Only the designated centre gives $R-1$ instead of $R$.
Without a square block every answer is common to all candidates.
\end{proof}

\begin{corollary}\label{cor:real}
Suppose the parameters are generic in an admissible open interval
of the positive real axis and \eqref{eq:criterion} holds.
If $\binom r{j-2}$ is odd, the same $n-1$ bound holds with real
coefficients in \eqref{eq:test}. In particular it holds for $r=14$.
\end{corollary}
\begin{proof}
The functions $G_b$ in \eqref{eq:parameters} are real on the
interval since $0<by_i<1$ for every label $b$.
Choose real bases for the inclusion maps and their quotient spaces.
The square block determinant is then a real homogeneous binary
form of degree $\binom r{j-2}$. Nonreal projective roots occur in
conjugate pairs. Odd degree guarantees a real direction for each
candidate. In the preceding proof take $u,v$ real.
The rank is still taken over $\C$.
\end{proof}

For example, with $r=14$ and ten listed centres, nine exact ranks
are necessary in the worst case and nine suffice. The argument
does not require all $1001$ exceptional directions to be real.

\section{The exceptional sizes and the first example}

We include the elementary enumeration of \eqref{eq:criterion} to specify
the range of the rank theorem. The equation is Singmaster's equation
\cite{Singmaster} with parameters $n=r$ and $k=j-2$. Cancelling
factorials, then completing the square, gives
\[
 (r-j+1)(r-j+2)=j(r+1),\qquad
 X^2-5Y^2=-4,\qquad X=5j-1,\quad Y=2r-3j+3.
\]
In the required range $X,Y>0$. For any positive solution with $Y\ge2$,
the transformation
\[
 (X,Y)\longmapsto
 \left(\frac{3X-5Y}{2},\frac{3Y-X}{2}\right)
\]
gives another positive solution with smaller second coordinate.
Indeed $X,Y$ have equal parity and $2Y\le X<\sqrt5\,Y$. The only
solution with $Y=1$ is $(1,1)$. Inverting the transformation gives
all positive solutions, and each step changes the sign of $X$ modulo
$5$. Thus those with $X\equiv4\pmod5$ start at $(4,2)$ and obey
\begin{equation}\label{eq:pell}
 (X,Y)\longmapsto
 \left(\frac{7X+15Y}{2},\frac{3X+7Y}{2}\right).
\end{equation}
The starting pair gives $j=1$. All subsequent pairs give integral
$j=(X+1)/5\ge6$ and $r=(Y+3j-3)/2$. Since
$Y^2=5j^2-2j+1\ge(j+5)^2$ for $j\ge6$, they have $r\ge2j+1$.
The first four pairs $(r,j)$ are
\[
 (14,6),\qquad(103,40),\qquad(713,273),\qquad(4894,1870),
\]
completing the enumeration in Theorem~\ref{th:main}.

\subsection{A pair sharing thirteen primes}
Let $b$ be the product of
\[
 13,\ 17,\ 19,\ 23,\ 29,\ 31,\ 37,\ 41,\ 43,\ 47,\ 53,\ 59,\ 47143
\]
and take $m=11b$, $m'=12611b$. These centres share $\binom{13}{6}=1716$
of their $3003$ six-element labels. From \eqref{eq:boolean} we have
$\dim J=12950$, and Lemma~\ref{lem:gap} gives $\rank R_u=9947$.
The blocks in \eqref{eq:block} have the following sizes and contributions
at a general direction.
\[
\begin{array}{c|r|r|r|r}
 j& h_j&t_j&f_j&\rank B_j\\ \hline
 3&364 &273&14&14\\
 4&1001&637&91&91\\
 5&2002&1001&364&364\\
 6&3003&1001&1001&1001
\end{array}
\]
Therefore $R=9947+14+91+364+1001=11417$. At each of the $1001$
exceptional directions at one centre only the last block loses rank,
and it loses exactly one. The other centre retains rank $11417$.

\subsection{Finite checks}
The script \texttt{anc/check.py} uses only the Python standard
library. It compares the integer equation with \eqref{eq:pell} through
$r=5000$ and checks the prime labels in the example. For exact matrix
calculations it uses $\mathbb F_7$. In the displayed example the
augmented matrices
\[
 [\,C_j\mid\diag(z)C_jC_{j-1}\,]
\]
at explicit weights have ranks $105,455,1365,3003$, respectively.
For reproducibility, order the $j$-subsets lexicographically by
their increasing tuples of indices and start anew at $s_0=1$ in each
layer. Give the $i$th row the integer weight $z_i$ defined by
\[
 s_i=(1664525s_{i-1}+1013904223)\bmod 2^{32},\qquad
 z_i=\lfloor s_i/256\rfloor\bmod 7 .
\]
Here each remainder is the least nonnegative one. The two parts of
a row record containment of $(j-1)$-subsets and $(j-2)$-subsets,
with respective nonzero multipliers $1$ and $2z_i$ when $z_i\ne0$.
Since all columns are independent, subtracting the number of columns
of $C_j$ gives the last column of the table.

With the same ordering of the thirteen shared
primes and each remaining prime last, the script changes the weight of
the final six-subset from $6$ to $1$ at one centre. This subset uses
the last prime, so all shared weights agree. The two augmented ranks
over $\mathbb F_7$ are then $3002$ and $3003$.

This computation also yields a characteristic-zero witness for the
two different determinants in the example. Lift the remaining weights
to the integers as above and allow the chosen weight $z$ to vary.
The first augmented determinant is an affine polynomial in $z$,
nonconstant since its reductions at $1$ and $6$ differ. At its
rational root the rank is exactly $3002$, since the value at $6$ has
full rank and the perturbation changes just one row. The other
determinant remains nonzero. This calculation concerns a single choice
of weights. The disjointness and simplicity of all roots on a general
line were proved in Section~\ref{sec:line}.

For $r=7,8$ the script also forms the full strict inclusion matrix $T$
on the nonempty proper subsets, puts $A=\exp T-I$, and uses a conjugate
$A'=(I+X)A(I+X)^{-1}$ with $X$ a weighted sum of active generators.
It obtains ranks $63,136$ for $[\,AT\mid(A'-A)T\,]$ in the two cases.
The largest factorial in these exponentials is $6!$, invertible modulo
$7$. These finite calculations check the block sizes and sample ranks.
The assertions for generic complex base points and for every direction
on the resulting line follow from the preceding proofs.

The script \texttt{anc/check\_extensions.py} checks the column choices
and the functionals $\ell_p$ at $120$ squarefree centres with seven
prime factors. It also checks the parity of the first four determinant
degrees and the query count under the one-exception rule.
The directory \texttt{anc/} contains both scripts and their outputs.

\section*{Author contributions, AI assistance and review}
Rui Hao directed the research on the geometry of divisibility and the use of local monodromy to distinguish integers as part of the series Complex Geometry of Integers.

OpenAI's ChatGPT and Codex assisted with mathematical arguments, finite computations and preparation of the English manuscript. This included extending the column argument to all odd squarefree centres, comparing centres of opposite parity, and deriving the finite-list and real-coefficient results. AI tools generated most of the English text.

Rui Hao has reviewed and understood parts of this work, including the main results, without independently checking every proof. He has authorized public posting of this version. The internal checks do not constitute external peer review.

\smallskip
\noindent\textit{Rights notice.} No permission is granted to use this manuscript for training or fine-tuning AI models without the rights holder's express written consent.

\end{document}